\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,71,103}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdfauthor={Wenxuan Chen},
  pdftitle={The integral Smith form of a weighted hexagon and a simply transitive action on its tilings}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathcal D}
\newcommand{\LL}{\mathcal L}
\newcommand{\m}{\mathfrak m}
\newcommand{\matA}{\mathcal A}
\newcommand{\matB}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eqv}{\mathrel{\sim}}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ZZ}{\Z[q,q^{-1}]}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\makeatother
\begin{document}
\title[Smith form and a group action on hexagon tilings]{The integral Smith form of a weighted hexagon\\
and a simply transitive action on its tilings}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{17 December 2026}
\begin{abstract}
We determine the Smith normal form over $\ZZ$ of the Kasteleyn--Percus
matrix of a semiregular hexagon weighted by volume. Each cyclotomic
factor of multiplicity $r$ in MacMahon's product occurs once in each
of the last $r$ diagonal entries. This proves the ordinary box cases
of Kuperberg's Conjectures 11 and 12. Specialization at $q=1$ gives
the invariant factors of the tiling group. We also give a combinatorial
interpretation of this group, answering the second part of Propp's
Problem 5. With the row color fixed, cyclic orders around the opposite
triangles give a simply transitive action on lozenge tilings. In box
coordinates each cube has a fixed weight in the Carlitz cokernel, and
the weights of the cubes in a plane partition sum to its group label.
The bijection follows from a determinant identity in the integral
group ring. The Smith form uses simultaneous minimization of valuations
of minors and a construction of compatible integral bases.
\end{abstract}
\maketitle

\section{The hexagon and its group}\label{sec:intro}

Let $x,y,z$ be positive integers. A lozenge tiling of the triangular lattice
hexagon with successive sides $x,y,z,x,y,z$ corresponds to a plane partition
$\pi$ in an $x\times y\times z$ box. Write $|\pi|$ for the number of cubes.
MacMahon's formula \cite[\S429]{Mac} gives
\begin{equation}\label{eq:mac}
 \mathcal M_{x,y,z}(q)=\sum_{\pi}q^{|\pi|}
   =\prod_{i=1}^{x}\prod_{j=1}^{y}
          \frac{1-q^{z+i+j-1}}{1-q^{i+j-1}}.
\end{equation}
The dual graph has a vertex for each unit triangle and an edge for each
possible lozenge. Its two color classes have size $m=xy+yz+zx$.
Let $M(x,y,z;q)$ be a Kasteleyn--Percus matrix with Laurent monomial edge
weights giving each matching the weight $q^{|\pi|}$ up to a common power
of $q$. All edge signs may be taken positive. At $q=1$ its cokernel
$G(x,y,z)$ is a finite abelian group of order $\mathcal M_{x,y,z}(1)$.
We determine its invariant factors from the three side lengths.

We work over $R=\ZZ$. Write $A\eqv_R B$ if $L A U=B$ for invertible
matrices $L,U$ over $R$. A Smith form is such a diagonal representative
with each entry dividing the next. Put $N=x+y$, $D=x+z$ and define
\begin{equation}\label{eq:T}
 e_j=[v^j]\prod_{h=0}^{N-1}(1+q^h v),\qquad
 T=T(x,y,z;q)=(e_{x+i-j})_{0\le i,j<z}.
\end{equation}
We use $e_j=0$ for $j\notin[0,N]$. At $q=1$ this gives the Carlitz matrix
$\bigl(\binom{x+y}{x+i-j}\bigr)_{0\le i,j<z}$.

For $d\ge2$ let $a,b,c$ be the least nonnegative residues of $x,y,z$
modulo $d$, respectively, and put $s=a+b+c$. Define
\begin{equation}\label{eq:delta}
 \delta_d=\max\{0,\min(a,b,c,d-a,d-b,d-c,s-d,2d-s)\}.
\end{equation}
Then $\delta_d\le\min(x,y,z)$ and $\delta_d=0$ for $d\ge x+y+z$.
Let $\Phi_d$ denote the $d$th cyclotomic polynomial. Define a sequence
$s_1\mid\cdots\mid s_z$ by the finite products
\begin{equation}\label{eq:factors}
 s_{z+1-j}=\prod_{\substack{d\ge2\\ \delta_d\ge j}}\Phi_d(q)
 \qquad (1\le j\le z).
\end{equation}

\begin{samepage}
\begin{theorem}\label{thm:main}
For every $d\ge2$ we have $\ord_{\Phi_d}\mathcal M_{x,y,z}=\delta_d$.
The two Smith forms over $R$ are
\[
 T\eqv_R\diag(s_1,\ldots,s_z),\qquad
 M(x,y,z;q)\eqv_R I_{m-z}\oplus\diag(s_1,\ldots,s_z).
\]
The equivalences use matrices of sizes $z$ and $m$, respectively.
Each entry is squarefree. Exactly $\min(x,y,z)$ entries are nonunits.
\end{theorem}
\end{samepage}

The upper bound on the number of nonunits follows from
\eqref{eq:delta}. Taking $d$ to be the sum of the two largest sides gives
$\delta_d$ equal to the smallest side. The theorem proves the assertions
of \cite[\S5.1, Conjectures 11 and 12]{K02} for $M(x,y,z;q)$.
In particular the factors are $q$-round in Kuperberg's terminology,
with all cyclotomic indices less than $x+y+z$.
The symmetry classes, modified regions and general Schur shapes in those
conjectures lie outside the scope of the theorem.

\begin{corollary}\label{cor:group}
Let $b_i=s_i(1)$. Then
\begin{equation}\label{eq:group}
 G(x,y,z)\simeq\bigoplus_{i=1}^z\Z/b_i\Z,\qquad
 v_p(b_{z+1-j})=\#\{h\ge1:\delta_{p^h}\ge j\}.
\end{equation}
For $0\le t\le z$ let $\Delta_{z-t}$ be the positive gcd of the minors
of order $z-t$ of $T(x,y,z;1)$, with $\Delta_0=1$. Then
\begin{equation}\label{eq:intermediate}
 v_p(\Delta_{z-t})=\sum_{h\ge1}\pos{\delta_{p^h}-t},
 \qquad u_+=\max(u,0).
\end{equation}
\end{corollary}

\begin{proof}
Evaluation at $1$ preserves both changes of basis and their inverses.
For $d>1$, $\Phi_d(1)$ equals $p$ if $d=p^h$ with $h\ge1$ and equals
$1$ otherwise. This follows by induction from
$\prod_{d\mid n,\,d>1}\Phi_d(1)=n$.
Thus \eqref{eq:factors} gives \eqref{eq:group}. Taking the product of
the first $z-t$ integer factors gives \eqref{eq:intermediate}.
\end{proof}

\subsection{The difference of two tilings}
The invariant factors describe the group abstractly. We next give its
elements a meaning on the hexagon. Write $\mathcal T$ for the set of
tilings and use $M=M(x,y,z;1)$ with positive entries on edges.
Fix the row color $I$ and column color $J$ of the triangles and an
orientation of the plane. Write $G=\Z^I/M\Z^J$ and $g_i$ for the class
of the $i$th coordinate vector. Each column triangle $j$ gives a relation
$\sum_{i\sim j}g_i=0$.

A tiling $P$ pairs $j$ to a neighbor $P(j)$. Read the neighbors in
the cyclic order given by the orientation. From $P(j)$ to $Q(j)$
count the starting neighbor and omit the final one, taking an empty
interval when the two coincide. Put
\begin{equation}\label{eq:difference}
 \Delta(P,Q)=\sum_{j\in J}\ \sum_{i\in[P(j),Q(j))_j}g_i .
\end{equation}

\begin{samepage}
\begin{theorem}\label{thm:action}
For every $P\in\mathcal T$ the map $Q\mapsto\Delta(P,Q)$ is a bijection
$\mathcal T\to G$. The rule
\[
             g\cdot P=Q\quad\Longleftrightarrow\quad\Delta(P,Q)=g
\]
defines a simply transitive action, natural under isomorphisms
preserving the row color and plane orientation. Reversing the
orientation negates all differences. For any fixed tiling $O$, the
abelian group law
\begin{equation}\label{eq:add}
       P\oplus_O Q=\Delta(O,Q)\cdot P
\end{equation}
has identity $O$ and is independent of the orientation.
\end{theorem}
\end{samepage}

Taking the empty box for $O$ gives a specific bijection with the Carlitz
cokernel. Theorem~\ref{thm:cubes} expresses it as a sum over individual
cubes. For example, in a box of side two, adding the one-cube tiling
to itself gives a tiling with four cubes (Example~\ref{ex:sum}).
The proof of Theorem~\ref{thm:action} is independent of the Smith form.

\subsection{The questions and previous results}
Propp \cite[Problem 5, p.~265]{Propp} combines two questions of
Kuperberg \cite[Questions 1 and 2]{K98}. In Propp's notation
$(a,b,c)=(x,z,y)$. Corollary~\ref{cor:group} determines the cokernel,
and Theorems~\ref{thm:action} and \ref{thm:cubes} interpret it on
tilings. Kuperberg \cite[\S4.2]{K02} discusses a simply transitive
action as a way to express a bijection without choosing an origin.

Taylor \cite[Theorem 3.1]{Taylor} constructs such an action for the
graphs $G^+$ of the Kenyon--Propp--Wilson construction. Kuperberg's
2024 lecture \cite[slides 2, 17--18]{K24} states the existence of an
efficient bijection for planar bipartite graphs with a perfect matching.
Here the difference is read directly from the cyclic orders of the graph.
We also describe a terminating local rule for translation by a generator.
For one boundary generator on $(a,a,1)$ boxes, the mean number of moves
of this rule grows at least exponentially in $a$
(Proposition~\ref{prop:time}). The matching bijection
can alternatively be deduced from the signed tiling theorem of
Doolittle and McDonough \cite[Theorem 3.7]{DM} by enlarging the
matrix, as we show in Section~\ref{sec:fragments}.

The row color matters. Interchanging the two colors transports the rule to
the dual cokernel. We show in Section~\ref{sec:symmetry} that even the
half-turn of a hexagon need not act affinely on any single group of the
required order. Our interpretation uses the bipartition and addresses
the ordinary hexagon in Problem~5.

Kuperberg \cite[Theorem 14]{K02} relates tiling matrices to Jacobi--Trudi
matrices by stable equivalence. Chen, Guo, Jin and Liu
\cite[Theorem 1.1, Lemma 2.6 and \S3]{CGJL} studied the integral matrices
via monomial complete intersections and reduced Toeplitz minors to maximal
minors of narrower rectangles. We give a short proof of the needed ideal
identity over any commutative ring in Lemma~\ref{lem:straight}.

Stanley \cite[Theorems 1.1 and 3.1]{Stanley} treats Jacobi--Trudi matrices
over $\Q[n]$ and $\Q(q)[y]$, with $y$ representing $q^n$.
His discussion after Example~1.2 relates the rectangular case to Problem~5.
The coefficient ring matters when one specializes. For the shape $(2,2)$
the first monic factor over $\Q[n]$ is $n$. At $n=4$ the ordinary
Jacobi--Trudi matrix has rows $(10,20)$ and $(4,10)$, whose entries have
gcd $2$. At $n=3$ they have gcd $1$. No constant rational multiple of $n$
recovers both gcds.

Conlon \cite[\S\S7,9--10]{Conlon} investigated cyclicity, predicted the
number of nonunit Laurent factors and treated small families.
The recent preprint of twinheterodox \cite{Boxes} proves the cyclicity
classification and the minimum generator formula. Its Theorem~3 gives
exactly \eqref{eq:factors} over $\Q[q,q^{-1}]$, and its equation~(4)
gives \eqref{eq:delta}. The matrix there has parameters $(z,x,y)$ and is
$T^{\mathsf T}$. Its Theorem~6 determines the entire $p$-primary group
when at most two powers $p^h$ have positive height. Its Corollary~5 and
Lemma~7 give divisibility for all minor sizes and the full ideal of entries,
respectively. Formula~\eqref{eq:intermediate} gives the exact valuations
asked for on p.~12 of that preprint. Our main result establishes the
integral Laurent equivalences, including the changes of basis at all
intersections of cyclotomic factors.

\subsection{Two specializations}
\begin{example}\label{ex:group}
For $(x,y,z)=(5,5,3)$ the nonzero heights at powers of $2$ are
$\delta_2=\delta_4=1$ and $\delta_8=3$. Thus the $2$-primary group is
$\Z/8\Z\oplus(\Z/2\Z)^2$. In fact
\[
 T(5,5,3;1)=
 \begin{pmatrix}252&210&120\\210&252&210\\120&210&252\end{pmatrix},
 \qquad (\Delta_1,\Delta_2,\Delta_3)=(6,396,731808).
\]
The invariant factors are $6,66,1848$. The middle gcd distinguishes the
displayed primary group from $(\Z/4\Z)^2\oplus\Z/2\Z$, which has the
same order and the same minimum number of generators.

Even the rational Laurent Smith form alone cannot distinguish the two
possibilities. Since $\delta_2=1$, the diagonal matrix
$\diag(s_1,\Phi_2 s_2,s_3/\Phi_2)$ has the same Smith form as $T$
over $\Q[q,q^{-1}]$. Indeed $\Phi_2$ is coprime there to
$s_3/(\Phi_2s_2)$, so the last two entries have gcd $s_2$ and lcm
$s_3$. At $q=1$ this comparison matrix has factors $6,132,924$,
giving the other primary group.
\end{example}

\begin{example}\label{ex:two}
For the cube of side $2$, \eqref{eq:T} gives
$e_1=(1+q)(1+q^2)$, $e_2=q(1+q^2)(1+q+q^2)$ and $e_3=q^3e_1$.
Thus $\det T=q^2\Phi_4^2\Phi_5$ and the two factors are
$\Phi_4$ and $\Phi_4\Phi_5$, as in \cite[\S10]{Conlon} and \cite[\S2]{Boxes}.
With volume weights the $(2)_q$ in the example following Conjecture~12
in \cite[p.~10 of the arXiv version]{K02} should therefore read
$(2)_{q^2}=1+q^2$. The specialization there, $\Z/2\Z\oplus\Z/10\Z$,
is correct.
\end{example}

\subsection{Proof strategy}
Section~\ref{sec:graph} eliminates unit blocks of the original matrix.
Sections~\ref{sec:action} and \ref{sec:cubes} prove the combinatorial
statements by a group ring identity and compute the weight of a cube.
Readers interested in the integral Smith form can proceed directly from
Section~\ref{sec:graph} to Section~\ref{sec:minor}.
Sections~\ref{sec:minor} and \ref{sec:chain} compute each determinantal
ideal. For example, $\Phi_2$ and $\Phi_4$ are coprime over $\Q[q]$ but
generate the proper ideal $(q+1,2)$ over $R$. Whenever several
cyclotomics vanish at one maximal ideal, we find a single choice of
complementary set attaining all their minima at once.
This yields the local Smith forms and already suffices for
Corollary~\ref{cor:group}. To obtain a global basis we group cyclotomics
by their multiplicity. Section~\ref{sec:patch} reduces the problem to
trivializing a line on each such group of factors.
Sections~\ref{sec:charts} and \ref{sec:unit} construct two generators
and extend their ratio to a unit. Section~\ref{sec:polynomial} records
the additional powers needed over $\Z[q]$ for the specific matrix~$T$.

\section{Eliminating the interior layers of the hexagon}\label{sec:graph}

\begin{proposition}\label{prop:graph}
Over $R$ one has $M(x,y,z;q)\eqv_R I_{m-z}\oplus T$.
For the weights in \eqref{eq:graph} below the reduction works over
$\Z[q]$, and $\det T=q^{z\binom{x}{2}}\mathcal M_{x,y,z}(q)$.
\end{proposition}

\begin{proof}
Put $F=x+y+z$. In the plane $u+v+w=F$ take the section
\[
 0\le u\le x+z,\qquad 0\le v\le y+z,\qquad 0\le w\le N.
\]
With the lattice directions $\epsilon_i-\epsilon_j$ scaled to unit length,
this is the required hexagon. Here $\epsilon_i$ are the coordinate vectors.
A unit cube of the enclosing rectangular region with lower corner
$\alpha=(i,j,h)$ cuts out a unit triangle precisely when the coordinate
sum of $\alpha$ is $F-2$ or $F-1$. The vertices in the first case are
$\alpha+\epsilon_s+\epsilon_t$ for $s<t$, and in the second they are
$\alpha+\epsilon_s$. Use the first class for columns and the second for
rows. The common sides give exactly the three possible terms in the map
\begin{equation}\label{eq:graph}
 u_{ijh}\longmapsto q^h u_{i+1,j,h}+u_{i,j+1,h}+u_{i,j,h+1}.
\end{equation}
Out of range terms are zero. Each bounded face of the dual graph is a
hexagon, so the all-positive signing satisfies the Percus rule
\cite[\S3.1]{K02}.

\smallskip
\noindent\emph{Weights.}
Use coordinates $(A,B,C)$ on the original box $[0,x]\times[0,y]\times[0,z]$.
The usual projection of its stepped surfaces along $(1,1,1)$
\cite[\S5.1]{K02} takes the form
\[
  (A,B,C)\longmapsto P=(A-C+z,C-B+y,B-A+x).
\]
Indeed the fiber at $(u,v,w)$ is parametrized by
\[
 \max(0,z-u,v-y)\le C\le\min(z,x+z-u,v),
\]
which is nonempty precisely on the section above. The empty surface consists
of the three lower coordinate faces, hence has $m$ unit squares, each
projecting to a lozenge. This also counts the triangles of each color.

View $\pi$ as an order ideal of cubes. For $0\le A<x$ and $0\le C<z$
let $b_{A,C}$ be its height in the $B$ direction. The unique surface
square normal to this direction above $(A,C)$ starts at $(A,b_{A,C},C)$.
Writing $P$ for its projection, the two triangles of this lozenge have
labels $P-\epsilon_1-\epsilon_3$ and $P-\epsilon_3$. Their common side
runs from $P$ to $P+\epsilon_2-\epsilon_3$. The edge weight is
$q^{b_{A,C}-A+x-1}$. The other two orientations have weight $1$.
Multiplying gives $q^{|\pi|+z\binom{x}{2}}$.

Any other Laurent unit weighting with the same relative matching weights
gives an equivalent matrix. In fact every bounded face supports a flip.
The fiber at its interior lattice point has integral endpoints and positive
length. Two successive integral points on it are opposite corners of a
unit cube. Adding that cube to the ideal of its strict predecessors
realizes the flip. Thus the ratios of the two edge weightings have
alternating product $1$ around each face, including any change of legal
signs. Orient edges from columns to rows and invert the ratios on reversal.
Multiplying around the faces inside a simple cycle gives product $1$ on
the cycle. Integration along a spanning tree now expresses each ratio as
a row unit divided by a column unit. Reversing the color convention
transposes the matrix, and $T^{\mathsf T}$ is obtained by reversing both
orders in $T$. Reversing the volume convention also gives the same
equivalence class since $e_j(q^{-1})=q^{-(N-1)j}e_j(q)$.

\smallskip
\noindent\emph{Unit pivots.}
Let $W=\Z[q][X,Y]/(X^{x+z},Y^{y+z})$ with its grading in $X,Y$, and put
$f=F-1$. At height $h$ the map within the layer is
\[
 B_h\colon W_{f-1-h}\longrightarrow W_{f-h},\qquad
 g\longmapsto(q^h X+Y)g.
\]
The block from source $h$ to target $h+1$ is the identity for $h<N-1$.
Order the targets by $1,\ldots,N-1,0$ and keep the sources in increasing
order. Separating the last block in each list gives
\[
\begin{pmatrix}A&V\\ C&0\end{pmatrix},
 \qquad C=(B_0,0,\ldots,0),
\]
where $A$ is upper block bidiagonal with identity diagonal and
superdiagonal $B_1,\ldots,B_{N-2}$. The only nonzero block of $V$ is
its bottom block $B_{N-1}$. Eliminating $A$ leaves
\[
 I_{m-z}\oplus(-CA^{-1}V)
   =I_{m-z}\oplus(-1)^{N-1}B_0\cdots B_{N-1}.
\]
For example, first multiply the upper block row by $A^{-1}$, then
clear the lower left and upper right blocks. All operations are invertible
over $\Z[q]$, including when $N=2$. The product acts from $W_{z-1}$
to $W_f$. In the respective bases
\[
 X^jY^{z-1-j},\qquad X^{x+i}Y^{y+z-1-i}\qquad (0\le i,j<z)
\]
its matrix is $T$. This proves the equivalence. It also proves the
determinant identity up to sign. The positive sign follows from the
Vandermonde quotient in Lemma~\ref{lem:complement} below, which is
positive for real $0<q<1$.
\end{proof}

\section{A group action from cyclic intervals}\label{sec:action}

\subsection{A determinant in the group ring}
We first count matchings in each cokernel class. We allow parallel edges
and signs in the lemma. The hexagon uses just the positive signs.
Let $I,J$ be the row and column sets of a finite bipartite multigraph,
$|I|=|J|=n\ge1$. An edge $e$ has endpoints $i(e),j(e)$ and a sign
$\sigma_e\in\{1,-1\}$. Write $\mathbf e_i$ for a row coordinate vector.
Form the matrix $K$ with columns
\[
 K_j=\sum_{j(e)=j}\sigma_e\mathbf e_{i(e)},\qquad
 A=\Z^I/K\Z^J,\quad g_i=[\mathbf e_i]\in A,
\]
and suppose $\det K\ne0$. At each column order its incident edges.
For an edge in this list let
\begin{equation}\label{eq:prefix}
 a_e=\sum_{f<e,\ j(f)=j(e)}\sigma_f g_{i(f)},\qquad
 p_e=a_e+\frac{\sigma_e-1}{2}g_{i(e)}.
\end{equation}
For a matching $P$ covering all vertices put
$\lambda(P)=\sum_{e\in P}p_e$.
Let $\varepsilon(P)$ be the sign of its bijection $J\to I$ times
$\prod_{e\in P}\sigma_e$, using the row and column orders of $K$.

\begin{lemma}\label{lem:group-ring}
For every $a\in A$ one has
\begin{equation}\label{eq:signed-count}
 \sum_{\lambda(P)=a}\varepsilon(P)=\operatorname{sgn}(\det K).
\end{equation}
In particular, if all matching terms have the same sign then
$\lambda$ is a bijection.
\end{lemma}

\begin{proof}
In $\Z[A]$ write $X^aX^b=X^{a+b}$. Give each edge $e$ the entry
$\sigma_e X^{p_e}$ and add the entries of parallel edges to form a
matrix $B$. The correction on a negative edge in \eqref{eq:prefix}
makes the identity
\[
   (X^{g_{i(e)}}-1)\sigma_e X^{p_e}
       =X^{a_e+\sigma_e g_{i(e)}}-X^{a_e}
\]
hold for either sign. Summing down a column telescopes to
$X^{[K_j]}-1=0$. Right multiplication by the adjugate of $B$ therefore
gives
\begin{equation}\label{eq:invariance}
          (X^{g_i}-1)\det B=0\qquad(i\in I).
\end{equation}
Translation by every $g_i$ preserves the coefficients of $\det B$.
As these classes generate $A$, all coefficients are equal.
The augmentation of $\det B$ is $\det K$ and $|A|=|\det K|$, so
\[
 \sum_P\varepsilon(P)X^{\lambda(P)}
      =\det B=\operatorname{sgn}(\det K)\sum_{a\in A}X^a .
\]
Comparing coefficients proves \eqref{eq:signed-count}.
\end{proof}

The column identity is the image of Fox's fundamental formula
\cite[eq.~(2.3)]{Fox} for the ordered word
$\prod_e x_{i(e)}^{\sigma_e}$ under $x_i\mapsto X^{g_i}$.
For a related use of Fox derivatives to weight individual determinant
terms in Heegaard diagrams, see Friedl, Juh\'asz and Rasmussen
\cite[\S4]{FJR}. The argument above only uses the column relations.

\begin{proof}[Proof of Theorem~\ref{thm:action}]
For the hexagon take $K=M$ at $q=1$. All matching terms have the
same sign by the face rule in Proposition~\ref{prop:graph}.
Cut the cyclic list at each $j$ just before the edge of $P$.
All signs are positive, so the label of $Q$ in \eqref{eq:prefix}
is exactly $\Delta(P,Q)$. Lemma~\ref{lem:group-ring} proves bijectivity.

A full circuit at $j$ contributes zero by the column relation. Thus
\[
 \Delta(P,Q)+\Delta(Q,S)=\Delta(P,S).
\]
Equivalently, with any fixed set of cuts the difference is
$\lambda(Q)-\lambda(P)$. It follows that $0\cdot P=P$ and
$h\cdot(g\cdot P)=(g+h)\cdot P$. There is precisely one group element
carrying $P$ to $Q$. Isomorphisms preserving the colors and orientation
preserve the intervals in \eqref{eq:difference}.

For the opposite orientation, the sum of the two interval contributions
at $j$ is $g_{P(j)}-g_{Q(j)}$ by the column relation. These endpoint
terms sum to zero since each matching uses each row once. Thus reversing
the orientation negates every difference. Finally, $P\mapsto\Delta(O,P)$
transports \eqref{eq:add} to addition in $G$. Negating this bijection
does not change the transported law.
\end{proof}

\subsection{Translation by a single triangle}\label{sec:translate}
The following rule realizes a generator on the hexagon using only
adjacent triangles. During the procedure one triangle of each color
is uncovered.

\begin{proposition}\label{prop:local}
To translate by $g_i$, remove the lozenge covering row $i$. Its column
$c$ is free. Remember its former row $r=i$ and start in the positive
direction of the cyclic order. Repeat the following step.

In the list of $c$ move from $r$ to the next neighbor $w$ in the current
direction. If $w=i$, match $c$ to $i$ and stop. Otherwise let $c'$ be
the column currently matched to $w$. Replace that pair by $(c,w)$,
set $(c,r)=(c',w)$ and reverse direction.

This procedure terminates at $g_i\cdot P$. Starting in the negative
direction gives $(-g_i)\cdot P$.
\end{proposition}

\begin{proof}
Store the free column in slot $i$ and every other column in the slot
of its matched row. This gives a permutation, even when the free
column is not adjacent to $i$. A state consists of this permutation,
the remembered row and the direction. Each nonfinal step swaps slots
$i,w$. The next state determines its predecessor uniquely. Its remembered
row is $w$, slot $w$ contains the column that just moved, and reversing
that move recovers the preceding neighbor. Swapping the slots back
recovers the permutation. The initial state has no predecessor since
only it remembers $i$. Thus no state can repeat, proving termination.

The initial and final permutations have the same sign. Hence the
number of swaps is even and the number of moves, including the last,
is odd. For bookkeeping let the free column retain its remembered
edge until it moves. A positive move from $r$ to $w$ contributes $g_r$
to the change of label, a negative move contributes $-g_w$.
The first positive move contributes $g_i$. Each subsequent negative
move to $w$ cancels with the next positive move from $w$.
The net difference is $g_i$. Starting in the opposite direction
negates the difference by Theorem~\ref{thm:action}.
\end{proof}

In particular the translations commute. To compute $P\oplus_O Q$
one may translate $P$ successively by the row classes in the intervals
from $O$ to $Q$ in \eqref{eq:difference}, in any order.

\begin{proposition}\label{prop:time}
On the $(a,a,1)$ hexagon there is a boundary row for which the mean
number of moves in Proposition~\ref{prop:local}, over all tilings, is at
least $\binom{2a}a/(2(2a-1))$.
\end{proposition}

\begin{proof}
Fix the row $i$ and run the positive procedure from all $D_0=|\det M|$
tilings. At a column $c$ count the net number of positive crossings of
each gap in the cyclic list, subtracting negative crossings. At degree
two the two gaps are distinct. The initial and final multisets of tilings
coincide, so at each edge the number of arrivals equals the number of
departures. All gaps at $c$ therefore have the same net count $w_c$.
Give the positive crossing after row $r$ weight $\mathbf e_r$ and the
reverse crossing weight $-\mathbf e_r$. The cancellations in the proof
of Proposition~\ref{prop:local} hold for these contributions in the
free abelian group $\Z^I$, yielding $Mw=D_0\mathbf e_i$. The mean length is at
least $\deg(c)|(M^{-1})_{ci}|$ for each $c$.

Suppress the third coordinate in \eqref{eq:graph}. The columns are the
points of $\{0,\ldots,a\}^2$ except $(a,a)$ and the rows are the same
grid except $(0,0)$. Take $i=(1,0)$. For $b=M^{-1}\mathbf e_i$, set
$b_{a,a}=0$ and use zero for negative indices. At every row,
\[
 b_{u,v}+b_{u-1,v}+b_{u,v-1}=\ind_{\{(u,v)=(1,0)\}}.
\]
Pascal's identity gives
$(-1)^{u+v}b_{u,v}=\binom{u+v}u b_{0,0}-\binom{u+v-1}{u-1}$
for $u+v>0$. Thus $b_{0,0}=1/2$ by the equation at $(a,a)$.
At the column $(a,a-1)$ of degree two we get
$|b_{a,a-1}|=\binom{2a}a/(4(2a-1))$, as required.
\end{proof}

\subsection{Two geometric interpretations}\label{sec:fragments}
There is also a degree proof of Lemma~\ref{lem:group-ring}. At column
$j$ concatenate the steps $\sigma_e\mathbf e_{i(e)}$ in list order,
one step per unit of time, starting at zero. Extend this polygonal path
by $\gamma_j(t+d_j)=\gamma_j(t)+K_j$, where $d_j$ is the number of
edges in the list. The map
\[
 \prod_j(\mathbb R/d_j\Z)\longrightarrow\mathbb R^I/K\Z^J,\qquad
 (t_j)_j\longmapsto\left[\sum_j\gamma_j(t_j)\right]
\]
is homotopic to the linear isomorphism obtained by replacing each
$\gamma_j(t)$ by $tK_j/d_j$. Its degree in the coordinate orientations
is $\operatorname{sgn}(\det K)$. For an integer lift $b$ of $a\in A$
the fiber of $[b+\tfrac12\mathbf1]$ avoids the boundaries of the unit
boxes in the source, since there at least one image coordinate is integral.
For the same reason a contributing box must choose all rows exactly once.
It then maps by a signed permutation and translation onto an open unit
cube, whose lower corner has class $\lambda(P)$ by \eqref{eq:prefix}.
The fiber contains precisely the centers of boxes with label $a$.
Their local degrees are $\varepsilon(P)$, giving \eqref{eq:signed-count}.

For clarity we give a second connection with earlier work. The positive
matching bijection follows by enlarging the matrix in the signed tiling
theorem of Doolittle and McDonough \cite[Lemma 2.2 and Theorem 3.7]{DM}.
Suppose the graph has all signs positive and all matching terms of one
sign. For a column with ordered neighbors $i_1,\ldots,i_d$ introduce
$d-1$ new coordinate vectors $w_1,\ldots,w_{d-1}$ used only by this
column, with $w_0=w_d=0$. Replace the column by the $d$ columns
\[
                (\mathbf e_{i_t},w_t-w_{t-1}),\qquad 1\le t\le d .
\]
The enlarged matrix is square and has the same cokernel. Indeed its
relations eliminate the auxiliary coordinates by
$-w_{k-1}=\sum_{t<k}\mathbf e_{i_t}$ and leave the original relation.

If there are no new coordinates the assertion is immediate. Otherwise
apply the cited theorem with the original rows on top and the new rows
below. A fragment keeps either the top part of a column or the negative
of its bottom part, setting the other part to zero. For nonsingularity
each block must keep exactly one top column, say $k$, since the remaining
columns must give a basis of its auxiliary space. The top parts must
form a permutation matrix. Thus nonsingular fragments correspond to
matchings and are unimodular.

Use a generic displacement with all coordinates positive to make all
parallelepipeds half open. Each nonsingular fragment contains one integer
point in its fundamental parallelepiped. Its top coordinates are zero.
In one bottom block write the displacement as
$\sum_{t\ne k}y_t(w_{t-1}-w_t)$ with $y_k=0$. Then $y_{t+1}-y_t>0$,
so exactly the coefficients for $t<k$ are negative. The half-open rule
of \cite[Lemma 2.2]{DM} selects the upper endpoint for these and the
lower endpoint for the others. The bottom coordinate is
$\sum_{t<k}(w_{t-1}-w_t)=-w_{k-1}$. Its class gives precisely the
prefix contribution in \eqref{eq:prefix}. By \cite[Theorem 3.7]{DM}
the signed multiplicity in each lattice class has absolute value one.
The number of fragments of full rank equals the number of matchings,
which equals the lattice index. Hence each class occurs exactly once.

\section{A formula for the group element of a plane partition}\label{sec:cubes}

\subsection{One weight per cube}
The presentation of $G$ in Section~\ref{sec:graph} identifies it with
a single graded component. Use $F=x+y+z$ as there and put
\[
 \mathcal R=\Z[X,Y,Z]/(X^{x+z},Y^{y+z},Z^{x+y},X+Y+Z),\qquad
 E=XY+YZ+ZX .
\]
The class of row $(i,j,h)$ is the monomial $X^iY^jZ^h$.
Indeed at $q=1$ each column in \eqref{eq:graph} gives the relation
obtained by multiplying its monomial by $X+Y+Z$. Consequently
\begin{equation}\label{eq:ring-model}
 G\simeq\mathcal R_{F-1}\simeq\Z^z/T(1)\Z^z,\qquad
 T(1)=\left(\binom{x+y}{x+i-j}\right)_{0\le i,j<z}.
\end{equation}
For the second isomorphism eliminate $Z=-X-Y$. Before imposing
$(X+Y)^{x+y}=0$, an integral basis in degree $F-1$ is
$X^{x+i}Y^{y+z-1-i}$ for $0\le i<z$. Multiplication of
$X^jY^{z-1-j}$ by $(X+Y)^{x+y}$ gives column $j$ of $T(1)$.
Here and below binomial coefficients with lower index out of range
are zero.

Choose the orientation in which the directions
$\epsilon_1,\epsilon_3,\epsilon_2$ in \eqref{eq:graph} occur in this
cyclic order, omitting missing neighbors at the boundary.
Identify a plane partition $\pi$ with its order ideal of unit cubes
and denote the corresponding tiling by $P_\pi$.

\begin{samepage}
\begin{theorem}\label{thm:cubes}
For a cube with lower corner $(A,B,C)$, where $0\le A<x$,
$0\le B<y$, $0\le C<z$, write
\[
  p=(u,v,w)=(A-C+z,C-B+y,B-A+x),\qquad
  v_p=X^{u-1}Y^{v-1}Z^{w-1}E\in\mathcal R_{F-1}.
\]
Then
\begin{equation}\label{eq:cubes}
 \Delta(P_\varnothing,P_\pi)=\sum_{(A,B,C)\in\pi}v_{p(A,B,C)}.
\end{equation}
These sums represent every class of the Carlitz cokernel exactly once.
Explicitly let $r=x-A$, $s=B+1$, $j=z-1-C$. An integer representative
of the contribution of this cube has coordinates
\begin{equation}\label{eq:cube-vector}
 (v_p)_i=(-1)^{r+s-1}
 \left(\binom{r+s}{r+i-j}-\binom{r+s-2}{r+i-j-1}\right),
 \qquad 0\le i<z .
\end{equation}
\end{theorem}
\end{samepage}

\begin{proof}
Each coordinate of $p$ is strictly between its bounds in
Section~\ref{sec:graph}. The two opposite corners of the cube project
to $p$. Adding this cube replaces its lower faces by its upper faces,
which exchanges the two matchings around the unit hexagon centered
at $p$. The three coordinate directions of the box project to
$\epsilon_1-\epsilon_3,\epsilon_3-\epsilon_2,\epsilon_2-\epsilon_1$,
respectively. The resulting changes, with the edge direction indexed
as in \eqref{eq:graph}, are
\[
\begin{array}{c|cc|c}
 \text{column}&\text{old direction}&\text{new direction}&\text{old row}\\ \hline
 p-\epsilon_1-\epsilon_2&2&1&p-\epsilon_1\\
 p-\epsilon_2-\epsilon_3&3&2&p-\epsilon_2\\
 p-\epsilon_1-\epsilon_3&1&3&p-\epsilon_3
\end{array}
\]
For instance the lower face normal to the $B$ direction is the last
pair in the old matching, as computed in Proposition~\ref{prop:graph}.
The other two follow by cycling the directions.
Each change advances by one step. Formula~\eqref{eq:difference} therefore
adds the three old row classes. Their sum in \eqref{eq:ring-model}
is $v_p$. Adding the cubes in any order extending the partial order
proves \eqref{eq:cubes}. Bijectivity follows from Theorem~\ref{thm:action}.

After substituting $Z=-X-Y$ the weight becomes
\[
 (-1)^w X^{u-1}Y^{v-1}(X+Y)^{w-1}\big((X+Y)^2-XY\big).
\]
Since $w=r+s-1$ and $x+i-u+1=r+i-j$, comparison of coefficients
gives \eqref{eq:cube-vector}.
\end{proof}

\begin{example}\label{ex:sum}
For the cube of side two, $T(1)$ has rows $(6,4)$ and $(4,6)$. The map
\[
 [(a,b)]\longmapsto(a\bmod 2,\ a+b\bmod 10)
\]
annihilates both column relations and is onto, hence is an isomorphism
by the determinant. Record heights in the $B$ direction with $A$
indexing rows and $C$ indexing columns. The first cube contributes
$(2,2)$ in \eqref{eq:cube-vector}, with label $(0,4)$.
Adding its three immediate successors to it gives the sum of vectors
$(2,2)+(-1,-1)+(-3,-4)+(2,1)=(0,-2)$, with label $(0,8)$.
Thus, using the empty box as origin,
\[
 \begin{pmatrix}1&0\\0&0\end{pmatrix}
 \ \oplus_{P_\varnothing}\
 \begin{pmatrix}1&0\\0&0\end{pmatrix}
 =
 \begin{pmatrix}2&1\\1&0\end{pmatrix}.
\]
The tiling with one cube has order five.
\end{example}

\subsection{Nonintersecting paths and the same label}\label{sec:paths}
We give a path interpretation of \eqref{eq:cube-vector}. The
Lindstr\"om--Gessel--Viennot cancellation works separately in every
cokernel class for the following choice of order.

In a finite directed acyclic network take $n$ distinct sources $a_i$
and $n$ distinct sinks $b_j$, with the two sets disjoint. Let
$T_{ij}$ count paths from $a_i$ to $b_j$ and suppose $\det T\ne0$.
Order the incoming edges at each vertex. List all paths from the sources
to a vertex $v$ recursively by their last edge, using the list at the
predecessor within each block. At a source the list consists of the
empty path. For a path $\alpha$ let $R(\alpha)_i$ count the preceding
paths in its list that start at $a_i$.

\begin{proposition}\label{prop:paths}
Consider families of vertex-disjoint paths, one to each sink and using
each source once. Label a family by $[\sum_j R(\alpha_j)]$ in
$\Z^n/T\Z^n$ and give it the sign of its endpoint permutation.
In each class the sum of these signs is $\operatorname{sgn}(\det T)$.
If the endpoint permutation is forced, the labeling is bijective.
\end{proposition}

\begin{proof}
First allow intersections. Treat each path to a sink as a separate
edge between its source and sink, with the given order at each sink.
Lemma~\ref{lem:group-ring} gives the signed count in each class.
In an intersecting family choose the first shared vertex $v$ in a
fixed topological order and the two least indexed sinks whose paths
use it. Exchange the prefixes up to $v$. This is a sign-reversing
involution since vertex multiplicities and the chosen sinks at $v$
are preserved. For a fixed suffix $\beta$ from $v$ to a sink the
paths ending in $\beta$ form a consecutive block ordered by the list
at $v$. Induction on the length of $\beta$ gives
$R(\alpha\beta)=C_\beta+R(\alpha)$ for a vector $C_\beta$ depending
only on $\beta$. Thus the involution preserves the sum of the integer
vectors even before taking classes.
\end{proof}

For the box, paths start at time zero at positions $i$ and finish
at time $N=x+y$ at positions $j-x$, with $0\le i,j<z$.
Each step either keeps the position or decreases it by one.
The path matrix is $T(1)$ of \eqref{eq:ring-model}. Disjoint paths
cannot change order, so the path to $j-x$ starts at $j$.
At arrival time $t$ put the decreasing step first for even $t$
and the level step first for odd $t$.

In the layer $C=z-1-j$ of a plane partition record a word with
$x$ decreasing steps and $y$ level steps. Put the $s$th level step
before the $r$th decreasing step precisely when the cube
$(x-r,s-1,C)$ is present. Such a word is unique since the heights
in this layer are nondecreasing in $r$. Nesting of consecutive layers
means that at each time the path with larger starting position has
made weakly fewer decreasing steps. This is exactly disjointness.

To see which bijection results, adding the cube exchanges a decreasing
step followed by a level step for the opposite pair. These steps end
at time $t=r+s$ and position $p=j-r$. Write $N_t(p)_i=\binom t{i-p}$
for the vector of path counts. The recursion for the lists gives the
change of $R$ as
\[
 \begin{cases}
 -N_{t-1}(p+1)-N_{t-2}(p), & t\ \text{even},\\
 \phantom{-}N_{t-1}(p)+N_{t-2}(p+2), & t\ \text{odd}.
 \end{cases}
\]
Indeed at even $t$ the old pair took the second block at each step
and the new pair takes the first block at each step. At odd $t$ these
roles are reversed. The common suffix contributes equally.
Pascal's identity makes both expressions
$(-1)^{t-1}(N_t(p)-N_{t-2}(p+1))$, precisely \eqref{eq:cube-vector}.
Subtracting the label of the empty partition gives the same bijection
as \eqref{eq:cubes}.

\subsection{What happens when the colors are exchanged?}\label{sec:symmetry}
Reversing the row and column convention gives differences $\Delta^\vee$
with values in $G^\vee=\Z^J/M^{\mathsf T}\Z^I$. These groups have
the perfect pairing
\[
             G\times G^\vee\longrightarrow\Q/\Z,\qquad
             ([a],[b])\longmapsto b^{\mathsf T}M^{-1}a\bmod\Z.
\]
A change of lift changes the value before reduction by an integer,
and vanishing against every $b$ forces $M^{-1}a$ to be integral.
The same holds on the other side. For a symmetry $f$ exchanging
colors the cyclic interval rule gives
\[
 \Delta^\vee(fP,fQ)=\epsilon(f) f_*\Delta(P,Q),
\]
where $\epsilon(f)$ is the orientation sign and $f_*\colon G\to G^\vee$
is induced by the vertex bijection. In general one cannot identify the
two difference maps on the \emph{same} ordered pairs of tilings.

\begin{proposition}\label{prop:colors}
There exists an isomorphism $\psi\colon G\to G^\vee$ such that
$\Delta^\vee(P,Q)=\psi\Delta(P,Q)$ for all tilings $P,Q$ if and only
if at least two box dimensions equal one.
\end{proposition}

\begin{proof}
The half-turn $\iota$ preserves orientation and exchanges colors.
Thus the stated condition is equivalent to the existence of an
automorphism $A$ of $G$ carrying every $\Delta(P,Q)$ to
$\Delta(\iota P,\iota Q)$. Write $L=(x+z,y+z,x+y)$.
Under the projection of Section~\ref{sec:graph}, central inversion of
the box induces $p\mapsto L-p$. It takes an order ideal to an upper
set, whose complement has the rotated boundary surface. Hence adding
a cube becomes removing one. Every interior lattice point $p$ is the
projection of a cube: the fiber interval in Section~\ref{sec:graph}
has integral endpoints and positive length. We can add that cube to
the ideal of its strict predecessors. We conclude that
\begin{equation}\label{eq:half}
               A v_p=-v_{L-p}\quad\text{for every interior }p.
\end{equation}
Conversely \eqref{eq:half} suffices since additions and removals of
cubes connect all tilings.

If at least two dimensions exceed one, permute the section coordinates
$(u,v,w)$ and their bounds $L$ so that $x,y\ge2$ and $z\le\min(x,y)$.
This preserves both colors and commutes with the half-turn.
Reversing orientation negates both difference maps. For $0\le j<z$ put
\[
       q_j=(x+j,y+z-1-j,2),\qquad
       p_l=L-q_j+\epsilon_l\quad(1\le l\le3).
\]
Each coordinate of $q_j$ lies between $2$ and the corresponding upper
bound minus one, and its coordinate sum is $F+1$. Thus each $p_l$ is
interior. Factoring $X+Y+Z$ in \eqref{eq:ring-model} gives
$\sum_l v_{p_l}=0$. Applying \eqref{eq:half} would give
\[
       0=\sum_l v_{q_j-\epsilon_l}
          =E^2 X^{x+j-2}Y^{y+z-3-j}.
\]
Now $E^2=(X^2+XY+Y^2)^2$ after eliminating $Z$. In the basis of
\eqref{eq:ring-model} these $z$ relations say that every column of
$B=(\max(0,3-|i-j|))_{0\le i,j<z}$ belongs to $T(1)\Z^z$.
In particular $\det T(1)$ divides $\det B$. But $B$ is the Gram matrix
of the $z$ shifts of $(1,1,1)$ in $\mathbb R^{z+2}$, so
$0<\det B\le3^z$ by linear independence and Hadamard's inequality.
On the other hand, \eqref{eq:mac} gives
\[
  \det T(1)=\prod_{j=0}^{z-1}\prod_{i=1}^x
       \left(1+\frac{y}{i+j}\right)>3^z.
\]
For each $j$ the first factor is at least $2$ and the second is
strictly greater than $3/2$. This is a contradiction.

Finally let $(x,y,z)=(1,1,n)$. In \eqref{eq:ring-model} we have
$Z^2=X^{n+1}=0$ and $Y=-X-Z$. Degree $n+1$ is generated by
$g=X^nZ$, of order $n+1$ by \eqref{eq:mac}. The interior points are
$p=(n+1-k,k,1)$ with $1\le k\le n$. Since $E=XY$ in this ring,
$v_p=X^{n+1-k}Y^k=(-1)^k k g$. Thus $v_{L-p}=(-1)^n v_p$,
and multiplication by $(-1)^{n+1}$ satisfies \eqref{eq:half}.
\end{proof}

There is an obstruction even if one is free to change the labeling.
In a $1\times3\times4$ box the $35$ tilings are indexed by
$4\ge a\ge b\ge c\ge0$. The half-turn acts by
$(a,b,c)\mapsto(4-c,4-b,4-a)$ and fixes just three tilings, with
$b=2$ and $a+c=4$. If it preserved a simply transitive action up to
an automorphism $\alpha$ of the acting group, choosing a fixed tiling
as origin would identify its fixed set with the subgroup fixed by
$\alpha$. Since $3$ does not divide $35$, no such action exists.
This explains the row color convention in Theorem~\ref{thm:action}.

\section{Minors and complementary sets}\label{sec:minor}

All intervals of integers $[u,v)$ include $u$ and exclude $v$.
Write $I_k(A)$ for the ideal of minors of order $k$ of $A$, with
$I_0(A)=(1)$. Fix $1\le k\le z$ and put $t=z-k$.

\begin{lemma}[Straightening Toeplitz minors]\label{lem:straight}
For a sequence $(h_i)_{i\in\Z}$ in any commutative ring, the minors of
order $k$ of $(h_{i-j})_{0\le i,j<z}$ generate the same ideal as
\[
 \det(h_{b-j})_{b\in B,\,0\le j<k},
 \qquad B\subset[-t,z),\quad |B|=k.
\]
Rows in a set are always taken in increasing order.
\end{lemma}

\begin{proof}
First take independent indeterminates $h_i$ over $\Z$. The substitution
\begin{equation}\label{eq:moment}
 h_i\longmapsto\sum_{\ell=1}^k Y_\ell X_\ell^i
\end{equation}
is injective on the additive group of homogeneous polynomials of degree
$k$ in the $h_i$. Indeed, the coefficient of $Y_1\cdots Y_k$ in the
image of a monomial is a sum of Laurent monomials over all permutations
of its exponent list. Distinct multisets of indices give disjoint
supports, and repetitions give positive integer multiplicities.

For an increasing $k$-tuple $I=(i_1,\ldots,i_k)$ put
\[
 A_I(X)=\det(X_\ell^{i_j})_{j,\ell=1}^k,\qquad
 \lambda(I)_j=i_{k+1-j}-(k-j).
\]
Writing $I_0=[0,k)$, the quotient $A_I(X)/A_{I_0}(X)$ is the Schur
Laurent polynomial $S_{\lambda(I)}(X)$. To see the properties we need,
subtract the smallest part of $\lambda(I)$ from all parts, factoring
out the corresponding power of $X_1\cdots X_k$. The remaining
alternant is divisible over $\Z$ by the Vandermonde, so the quotient
is symmetric and integral. Comparison of leading monomials gives
lexicographic leading exponent $\lambda(I)$ with coefficient $1$.
The exponent of each variable lies between the smallest and largest
parts, by the factor just extracted and the degrees in that variable.

Under \eqref{eq:moment}, a minor on rows $I$ and columns $J$ becomes
$(\prod_\ell Y_\ell) A_I(X) A_J(X^{-1})$ by matrix multiplication.
Remove the common factor
$(\prod_\ell Y_\ell) A_{I_0}(X)A_{I_0}(X^{-1})$ from all images.
For the original minors the resulting polynomials are
\[
 S_\lambda(X) S_\mu(X^{-1}),\qquad
 t\ge\lambda_1\ge\cdots\ge\lambda_k\ge0,\quad
 t\ge\mu_1\ge\cdots\ge\mu_k\ge0.
\]
The leading exponent of each product is $(\lambda_i-\mu_{k+1-i})_{i=1}^k$.
Indeed for $J=(j_1,\ldots,j_k)$ the inverted alternant $A_J(X^{-1})$
has leading exponent $(-j_1,\ldots,-j_k)$. That of $A_{I_0}(X^{-1})$
is $(0,-1,\ldots,1-k)$. The proposed generators give the polynomials
$S_\nu(X)$ with $t\ge\nu_1\ge\cdots\ge\nu_k\ge-t$.

Both families span the symmetric Laurent polynomials with every exponent
in $[-t,t]$ over $\Z$. Indeed every possible leading exponent $\nu$ occurs
with coefficient $1$ in each family. In the first take
$\lambda_i=\max(\nu_i,0)$ and $\mu_i=\max(-\nu_{k+1-i},0)$.
Successive cancellation of leading terms terminates since the exponent
set is finite. Injectivity in degree $k$ gives equality of the integral
spans before substitution. Specializing the $h_i$ proves the claim.
\end{proof}

Apply the lemma with $h_i=e_{x+i}$ and shift the row labels by $x$.
Rows outside $[0,N+k)$ are zero. The resulting determinants are
\[
 D_B=\det(e_{b-j})_{b\in B,\,0\le j<k},\quad
 B\subset [x-t,D)\cap[0,N+k),\quad |B|=k .
\]
Their complements $S=[0,N+k)\setminus B$ run over the $N$-element
subsets containing the first $\pos{x-t}$ and last $\pos{y-t}$ points
of $[0,N+k)$.

\begin{lemma}[Complement formula]\label{lem:complement}
For any $k$-element $B\subset[0,N+k)$ write
$S=\{w_0<\cdots<w_{N-1}\}$ for its complement. Then
\begin{align}
 D_B=P_k(S)
 &\coloneqq\frac{\det(q^{-i w_j})_{0\le i,j<N}}
                  {\det(q^{-i(k+j)})_{0\le i,j<N}}\label{eq:P}\\
 &=q^{\sum_{j=0}^{N-1}j(k+j-w_j)}
   \frac{\prod_{u<v,\ u,v\in S}(1-q^{v-u})}
        {\prod_{0\le i<j<N}(1-q^{j-i})}.\label{eq:V}
\end{align}
\end{lemma}

\begin{proof}
Over $\Q(q)$ consider the coefficient and evaluation matrices
\[
 A=(e_{s-j})_{0\le s<N+k,\,0\le j<k},\qquad
 L=((-q^{-i})^s)_{0\le i<N,\,0\le s<N+k}.
\]
Evaluation at the roots of the product in \eqref{eq:T} gives $LA=0$.
Let $J_S$ consist of the coordinate columns labelled by $S$, put
$F_S=[A\mid J_S]$ and let $S_0=[k,N+k)$. We have $\det F_{S_0}=1$
by triangularity and $LJ_{S_0}$ is invertible by Vandermonde.
The change of coordinates $F_{S_0}^{-1}F_S$ has diagonal blocks
$I_k$ and $(LJ_{S_0})^{-1}LJ_S$ and zero lower left block.
Expanding $\det F_S$ along the coordinate columns gives the sign
$(-1)^{\sum_{w\in S}w-\sum_{w\in S_0}w}$ times $D_B$.
The signs in the evaluation determinants cancel this sign, giving
\eqref{eq:P}. Vandermonde expansion gives \eqref{eq:V}.
\end{proof}

For a finite set of integers $S$ write $n_d(S)$ for its vector of
residue counts modulo $d$. Set
\[
 E_d(S)=\sum_{v\bmod d}\binom{n_d(S)_v}{2},\qquad
 F_d(S)=E_d(S)-E_d([0,N))\quad (|S|=N).
\]
Moving a point from a class with at least two more points than another
to that other class decreases $E_d$. Thus $F_d(S)\ge0$, with equality
precisely when the counts differ by at most one. We call such a vector
balanced. By \eqref{eq:V},
\begin{equation}\label{eq:factor}
 P_k(S)=q^{\omega_k(S)}\prod_{d\ge2}\Phi_d(q)^{F_d(S)},\qquad
 \omega_k(S)=\sum_{j=0}^{N-1} j(k+j-w_j).
\end{equation}
Indeed $d$ divides a difference exactly when the two points have the
same residue. The exponent for $d=1$ cancels, and $w_j\le k+j$.
For any set $S$ of $N$ integers we use \eqref{eq:P} to define $P_k(S)$.
The formulas \eqref{eq:V} and \eqref{eq:factor} still hold, now with
possibly negative $\omega_k(S)$, and $P_{k+h}(S+h)=P_k(S)$.

\section{Determinantal ideals over the integral Laurent ring}\label{sec:chain}

The gcd of the polynomials in \eqref{eq:factor} uses a separate minimum
for each $d$. To generate that gcd as an ideal we must control the
cyclotomic factors through a common maximal ideal.

\begin{lemma}[Simultaneous minima]\label{lem:chain}
Let $U$ be a finite interval of integers, and let $C$ be the union of
two disjoint subintervals, either of which may be empty. Given a chain
of positive integers ordered by divisibility, one can order $U\setminus C$
so that adjoining any prefix to $C$ minimizes $E_d$ for every $d$ in
the chain among all sets of that size between $C$ and $U$.
\end{lemma}

\begin{proof}
Write $\ell_d=n_d(C)$, $u_d=n_d(U)$ and, for integers $h\ge0$, take
coordinatewise bounds
\[
 W_d(h)=\min\{u_d,\max(\ell_d,h)\}.
\]
The successive costs of adding points in class $v$ are
$\ell_{d,v},\ell_{d,v}+1,\ldots,u_{d,v}-1$.
The vector $W_d(h)$ results from taking all increments of cost $<h$.
Consequently a path of counts increasing by one point at a time is
optimal at every size if it passes through all $W_d(h)$.
Indeed between $W_d(h)$ and $W_d(h+1)$ all available increments needed
to reach the latter cost $h$.

If $d\mid e$, let $\pi_{d,e}$ sum counts modulo $e$ over classes equal
modulo $d$. We claim that each $\pi_{d,e}W_e(j)$ is comparable
coordinatewise with every $W_d(h)$. To prove this, observe at any
modulus $e$ that $u_e$ is balanced and
\[
 \ell_e=g+\ind_I+\ind_J
\]
for two cyclic intervals $I,J$ of residues, where $g$ is the sum of
the integer quotients of the two lengths by $e$.
If $j>\min u_e$ then $W_e(j)=u_e$. Otherwise $W_e(j)=\max(\ell_e,j)$.
Besides $\ell_e$, $u_e$ and constant vectors, the only possibility is
\begin{equation}\label{eq:middle}
 \max(\ell_e,g+1)=g+1+\ind_{I\cap J}
\end{equation}
when $\ell_e$ takes both values $g$ and $g+2$.
In that case cutting the circle at an uncovered residue shows that
$I\cap J$ is a single cyclic interval. Its indicator projects to a
balanced vector at every divisor, since it counts a consecutive interval.

Thus $v=\pi_{d,e}W_e(j)$ is either $\ell_d$ or balanced, and always
$\ell_d\le v\le u_d$. A balanced integer vector is comparable with any
constant integer vector. If the exceptional vector \eqref{eq:middle}
occurs at modulus $d$, with baseline $g_d$, a balanced $v$ satisfies
$\max v\ge\max\ell_d=g_d+2$ and hence $\min v\ge g_d+1$. It therefore
dominates $\max(\ell_d,g_d+1)$. This proves the claim.

Discard moduli larger than the diameter of $U$, for which there are no
collisions, and adjoin modulus $1$. The empty interval is immediate.
For each $d$ in this finite chain collect all the vectors
\[
 \mathcal T_d=\{\pi_{d,e}W_e(j): d\mid e,\ e\text{ in the chain},\
 j\ge0\}.
\]
These are totally ordered coordinatewise. Indeed compare two of them
at the smaller of their source moduli by the claim, then project to $d$.
Equal totals therefore give identical vectors.

Start at modulus $1$ with the sequence of sizes from $|C|$ to $|U|$.
Suppose the path at $d$ passes through $\mathcal T_d$, and let $e$ be
the next modulus. Between two consecutive distinct vectors $v,w$ of
$\mathcal T_e$, the path at $d$ passes from $\pi_{d,e}v$ to $\pi_{d,e}w$
at the prescribed totals. For each parent class, label its steps in
this segment by child classes $i$ with multiplicities $w_i-v_i$.
The sums agree by projection. This refines the path through
$\mathcal T_e$ without altering any coarser counts. At the last modulus
choose any unused available point in the indicated class at each step.
The path ends at full capacity, and every projected path passes through
all its $W_d(h)$, as required.
\end{proof}

\begin{lemma}\label{lem:gcd}
Suppose $U$ is an interval, $C$ is as in Lemma~\ref{lem:chain} and
$|C|\le N\le|U|$. Over $R$ the elements $P_k(S)$ for
$C\subseteq S\subseteq U$, $|S|=N$, generate the ideal
\[
 \left(\prod_{d\ge2}\Phi_d^{\min_S F_d(S)}\right).
\]
\end{lemma}

\begin{proof}
In a residue field of $R$ write $\xi$ for the image of $q$. The
indices $d$ with $\Phi_d(\xi)=0$ form a divisibility chain.
In characteristic zero only the order of $\xi$ can occur.
In characteristic $p>0$, if this order is $l$, the indices are
$lp^j$ for $j\ge0$. Indeed $p\nmid l$, the roots of $X^l-1$ are simple,
and for $p\nmid b$, $j\ge1$,
\[
 \Phi_{bp^j}(X)=\frac{\Phi_b(X^{p^j})}{\Phi_b(X^{p^{j-1}})}
      \equiv \Phi_b(X)^{p^j-p^{j-1}}\pmod p.
\]
If $\xi$ has infinite order the chain is empty. Divide the elements
in the statement by the displayed gcd. At each maximal ideal,
Lemma~\ref{lem:chain} gives a single $S$ attaining every minimum on the
corresponding chain. Its quotient is nonzero in the residue field by
\eqref{eq:factor}. Hence the quotients generate the unit ideal.
\end{proof}

\begin{lemma}[One modulus]\label{lem:one}
For the complementary sets of Section~\ref{sec:minor} and $d\ge2$,
$\min_S F_d(S)=\pos{\delta_d-t}$.
\end{lemma}

\begin{proof}
A balanced initial count vector can be kept balanced while filling an
interval to any allowed size. If all minimum classes were full, the
balanced capacities would force all other classes to be full as well.
Thus if $x<t$ or $y<t$, at most one fixed interval is nonempty and
the minimum is zero, as required.

Assume $x,y\ge t$. The fixed lengths are $x-t,y-t$ and the intervening
length is $z+t$. We must add $2t$ points. Let $X,Y,Z$ be the respective
residues of $x-t,y-t,z+t$ modulo $d$, and put $S'=X+Y+Z$.
Apart from the constant
$g=\lfloor(x-t)/d\rfloor+\lfloor(y-t)/d\rfloor$ the initial counts are
the sum of the indicators of the cyclic intervals
\[
 I=[0,X),\qquad J=[X+Z,X+Z+Y)\pmod d.
\]
Put $H=|I\cap J|$ and $G=d-X-Y+H$. There are $H$ high classes of
size $g+2$ and $G$ low classes of size $g$. We claim that
\begin{equation}\label{eq:cost}
 \min_S F_d(S)=\max(0,\min(H,G-2t)).
\end{equation}
If either kind is absent the initial counts are balanced.
Otherwise every capacity is at least $g+1$ since some class has $g+2$.
First fill distinct low classes up to $g+1$ until the additions or
the low classes run out. These are the cheapest increments.
After all low classes are filled one can continue in balance.
If $G>2t$, balancing the final counts without any restrictions would
pair high and remaining low classes, saving one collision per pair.
This gives \eqref{eq:cost}.

For $S'\le d$ the arcs are disjoint, and for $S'\ge2d$ they cover the
circle. For $d<S'<2d$,
\begin{align*}
 H&=\min(X,Y,d-Z,S'-d),\\
 G&=\min(d-X,d-Y,Z,2d-S').
\end{align*}
Indeed the overlap is $\min(X,S'-d)$ if $X+Z\le d$ and
$\min(Y,d-Z)$ otherwise. The formula for $G$ follows by subtraction.
If \eqref{eq:cost} is positive, these formulas force
$0<X,Y<d-2t$ and $2t<Z<d$. Thus $a=X+t$, $b=Y+t$, $c=Z-t$
and $s=S'+t$. Substitution gives $\min(H,G-2t)=\delta_d-t$.
Conversely if $\delta_d>t$ then $t<a,b,c<d-t$ and
$d+t<s<2d-t$. The same substitutions hold without wraparound and
give a positive value in \eqref{eq:cost}.
\end{proof}

\begin{proposition}\label{prop:ideal}
For $0\le k\le z$ set
\[
 g_k=\prod_{d\ge2}\Phi_d^{\pos{\delta_d-z+k}}=s_1\cdots s_k .
\]
Then $I_k(T)=(g_k)$ in $R$. At each maximal ideal of $R$ the matrix
$T$ is equivalent over the local ring to $\diag(s_1,\ldots,s_z)$.
\end{proposition}

\begin{proof}
The ideal formula follows from Lemmas~\ref{lem:straight}--\ref{lem:one}
for $k\ge1$, and $g_0=1$. At a local ring divide all entries by $s_1$.
The quotients generate the unit ideal, so a unit pivot gives $1\oplus B$.
For $j\ge1$ one has
$I_j(1\oplus B)=I_{j-1}(B)$ by expansion of minors. Hence
$I_{j-1}(B)=(g_j/s_1^j)$, and induction gives the desired form
after restoring the common factor.
\end{proof}

At $k=z$ there is just one complementary set,
$[0,x)\cup[D,D+y)$. In \eqref{eq:V} its power of $q$ is
$z\binom{x}{2}$. Pairing this formula with Proposition~\ref{prop:graph}
gives $\mathcal M_{x,y,z}=\prod_{d\ge2}\Phi_d^{\delta_d}$.
In particular, the ideal computation recovers the multiplicities in
\cite[eq.~(4)]{Boxes}. We now address the existence of global bases.

\section{A criterion for a global Smith form}\label{sec:patch}

We prove a criterion for matrices whose proposed diagonal entries are
squarefree products of cyclotomics. Its purpose is to keep track of the
integral structure at primes where several such polynomials vanish.
A line will mean a projective module of constant rank one.

Let $A\in M_n(R)$ and write $f_1\mid\cdots\mid f_n$ for nonzero
squarefree products of cyclotomics, allowing the empty product. Assume
that $A$ is equivalent to $\diag(f_1,\ldots,f_n)$ at every maximal
ideal of $R$. Let $H_r$ be the product of those cyclotomics which occur
in precisely $r$ of the $f_i$. Thus
\begin{equation}\label{eq:Hr}
 f_i=\prod_{r\ge n-i+1} H_r,\qquad
 H_r=f_{n-r+1}/f_{n-r}\quad(1\le r<n).
\end{equation}
For $1\le r<n$ with $H_r\ne1$, set $C_r=R/(H_r)$, $k=n-r$, and
\begin{equation}\label{eq:normalized}
 K_r=\ker(A\colon C_r^n\longrightarrow C_r^n),\qquad
 B_k=\frac{\bigwedge^k A}{f_1\cdots f_k},\qquad
 \LL_r=\operatorname{im}(B_k\bmod H_r).
\end{equation}
The entries of the exterior power in the standard bases are the minors
of order $k$. The divisibility defining $B_k$ holds locally at every
maximal ideal and hence over $R$.

\begin{samepage}
\begin{proposition}\label{prop:criterion}
The kernel $K_r$ is a projective direct summand of rank $r$ and
$\LL_r$ is a line and a direct summand of $\bigwedge^k C_r^n$.
There is an equivalence $A\eqv_R\diag(f_1,\ldots,f_n)$ if and only if
each $\LL_r$ is free. When this holds the right change of basis can be
taken to be a product of elementary matrices.
\end{proposition}
\end{samepage}

\begin{proof}
\emph{The kernel and its determinant.}
For $i\le k$ the element $f_i$ is a nonzerodivisor on $C_r$ since
$f_i$ and $H_r$ have no common irreducible factor in the unique
factorization domain $R$. The remaining entries are zero on $C_r$.
Hence in every local Smith basis the last $r$ source vectors form a
basis of $K_r$. Both $K_r$ and its quotient in $C_r^n$ are locally free
and finitely presented, so the quotient is projective and the sequence
splits. At an intersection the kernel after passing to the residue
field may be larger than the fiber of $K_r$.

In the same bases the normalized exterior power has first diagonal
entry $1$, from indices $1,\ldots,k$. Every other diagonal entry
is divisible by $f_{k+1}/f_k=H_r$. It follows locally, and hence
globally, that $B_k\bmod H_r$ induces an isomorphism
\begin{equation}\label{eq:line}
 \det(C_r^n/K_r)\xrightarrow{\ \sim\ }\LL_r,\qquad
 \det(C_r^n/K_r)\simeq(\det K_r)^* .
\end{equation}
Here $\det P$ denotes the top exterior power and the second isomorphism
uses the standard volume form. For the first, the map kills every
wedge with a factor from $K_r$ by the local description, and the induced
map identifies its source locally with a coordinate summand.
This also proves the direct summand assertion and necessity.

\smallskip
\emph{Free bases on a single quotient.}
We recall an elementary splitting argument for the rings in use.
For a nonempty squarefree product $H$ of cyclotomics, $C=R/(H)$ is
finite free over $\Z$, since $H$ is monic with unit constant term.
The algebra $C\otimes\Q$ is a product of number fields.
Every finite projective $C$-module $P$ of constant rank $a>0$ satisfies
\begin{equation}\label{eq:split}
 P\simeq C^{a-1}\oplus\det P .
\end{equation}
For $a\ge2$, choose $v\in P$ nonzero on each field component, by
clearing denominators. It vanishes in only finitely many maximal
fibers. Indeed the ideal of values $\{\ell(v):\ell\in P^*\}$ becomes
the unit ideal over $\Q$, so contains a nonzero integer, and duals of
projectives commute with passage to the fibers.
Choose $w$ nonzero in each exceptional fiber by the Chinese remainder
theorem. We can also make $v,w$ independent over each number field.
Choose $w_0$ independent of $v$ there and add $tN_0w_0$ to $w$, where
$N_0$ is a nonzero integer in all exceptional ideals and $t\in\Z$
avoids finitely many values. Apply the same finiteness argument to
$v\wedge w$. At each of the finitely many fibers where they are
dependent, at least one of $v,w$ is nonzero. Choose $b\in C$ by the
Chinese remainder theorem so that $v+bw$ is nonzero there, hence
everywhere. Some functional takes $v+bw$ to $1$ since its ideal of
values lies in no maximal ideal. This splits off one copy of $C$.
Induction proves \eqref{eq:split}.

Suppose now that all $\LL_r$ are free. By \eqref{eq:line} and
\eqref{eq:split}, $K_r$ and a complement are free. Choose
$V_r\in\SL_n(C_r)$ whose last $r$ columns form a basis of $K_r$,
scaling one column by a unit to prescribe the determinant.

\smallskip
\emph{Compatibility at all intersections.}
Let $J=\{r:1\le r<n,\ H_r\ne1\}$. If $J$ is empty, the right change
of basis can be the identity, as the final column argument below shows.
Otherwise put
\[
 H=\prod_{r\in J}H_r,\qquad P_r=H/H_r,\qquad
 \mathfrak a=\sum_{r\in J}(P_r),\qquad
 S=R/\mathfrak a,\qquad S_r=C_r/P_r C_r .
\]
The ring $S$ is finite because $H\in\mathfrak a$ and the $P_r$
generate the unit ideal over $\Q[q,q^{-1}]$, so $\mathfrak a$ contains
a nonzero integer. Each $S_r$ is a quotient of $S$ as $H_r\mid P_l$
for $l\ne r$. We retain these rings with their nilpotents.

For each maximal ideal $\m$ containing $\mathfrak a$, choose a local
right Smith basis $W_\m$ over $R_\m$ of determinant $1$, compensating
on the left for any column scaling. For all $r\in J$ with $H_r\in\m$,
the last $r$ columns of $W_\m$ and $V_r$ span the same kernel over
$(C_r)_\m$. Thus there
\[
 W_\m^{-1}V_r=\begin{pmatrix}B&0\\ *&F_r\end{pmatrix},
 \qquad F_r\in\GL_r((C_r)_\m).
\]
Lift $\det F_r$ to a unit $\alpha_r\in R_\m$ and take
$\alpha_r=1$ at unused indices, including $0$ and $n$. Multiply
column $n-j+1$ of $W_\m$ by $\alpha_j/\alpha_{j-1}$ for $1\le j\le n$.
The total product is $1$ and the last $r$ multipliers have product
$\alpha_r$. Thus, for every relevant $r$ at once, both diagonal
blocks of the new comparison matrix have determinant $1$.

The decomposition of the finite ring $S$ into local factors gives a
matrix $W\in\SL_n(S)$ from the adjusted $W_\m$. Over $S_r$ the matrix
$(W^{-1}V_r)^{-1}$ is block lower triangular with both diagonal blocks
of determinant $1$. Lift it to a matrix $T_r$ of the same type over
$C_r$. To do this, lift the lower left block arbitrarily and factor each
diagonal block into elementary matrices over $S_r$ before lifting. Over
a finite commutative ring such a factorization follows by working over
its local factors, eliminating with unit pivots and using that
$\diag(u,u^{-1})$ is elementary in the sense of being a product of
transvections. A block of size one is already $1$.

Now the last $r$ columns of $V'_r=V_rT_r$ still form a basis of $K_r$,
and $V'_r$ agrees with $W$ over $S_r$. Lift $W$ entrywise to
$Z\in M_n(R)$. If $S=0$, take $Z=0$ and $V'_r=V_r$.
Choose $Z_r\in M_n(R)$ so that
$V'_r-Z\equiv P_rZ_r\bmod H_r$. Then
\begin{equation}\label{eq:combined}
 \overline U=\left(Z+\sum_{r\in J}P_r Z_r\right)\bmod H
                  \ \in\SL_n(R/(H)).
\end{equation}
Indeed it reduces to $V'_r$ modulo each $H_r$, and the determinant
minus $1$ is divisible by each $H_r$, hence by their product.

\smallskip
\emph{Lifting and removing column factors.}
Choose a common multiple $L$ of all the indices in $H$.
Since $H\mid q^L-1$, the ring $R/(H)$ is a homomorphic image of the
integral group ring of a finite cyclic group.
Guyot's Theorem~A \cite{Guyot} says that all such images are generalized
Euclidean rings. In the commutative case this means
$\SL_n=E_n$ for every $n\ge2$, where $E_n$ is generated by elementary
transvections. Thus the elementary factors of \eqref{eq:combined} lift
individually to give $U\in E_n(R)$. Take $U=I_n$ if $J$ is empty.

The last $r$ columns of $AU$ vanish modulo $H_r$ for $r\in J$.
Also $H_n=f_1$ divides every entry of $A$ by the local hypothesis.
By \eqref{eq:Hr} we may divide column $i$ by $f_i$, obtaining
$AU=B\diag(f_1,\ldots,f_n)$ with $B\in M_n(R)$.
Its determinant is a unit at every maximal ideal, again by the local
hypothesis, so $B^{-1}$ exists over $R$. This proves sufficiency.
\end{proof}

\section{Two families of minors for the same line}\label{sec:charts}

Apply Proposition~\ref{prop:criterion} to $A=T$ and $f_i=s_i$,
using Proposition~\ref{prop:ideal}. Fix $1\le r<z$ with
\[
 \D=\{d\ge2:\delta_d=r\}\ne\varnothing,\qquad
 k=z-r,\quad H=H_r=\prod_{d\in\D}\Phi_d,\quad C=R/(H).
\]
In particular $x,y,z\ge r$. Our task is to generate
$\LL=\LL_r\subset\bigwedge^k C^z$ by one vector.
For $d\in\D$ the residues in \eqref{eq:delta} satisfy
\begin{equation}\label{eq:ranges}
 r\le a,b,c\le d-r,\qquad d+r\le s\le 2d-r.
\end{equation}
The two families below are adapted to the two possible orders of
$a+c$ and $d$. Where these are equal both families work. This happens
precisely at the indices dividing $D=x+z$.

\subsection{Coordinates}
Label the rows of $T$ by $u\in[x,D)$ and the columns by $j\in[0,z)$,
so the entries are $e_{u-j}$. For $J\subset[x,D)$ of size $r$ put
$I=[x,D)\setminus J$ and define
\begin{align}
 A_J&=\det(e_{u-j})_{u\in I,\,r\le j<z},\label{eq:A}\\
 B_J&=\det(e_{u-j})_{u\in I\cup[D,D+r),\,0\le j<z}.\label{eq:B}
\end{align}
Thus $A_J$ uses the last $k$ columns and $B_J$ appends $r$ rows to
the selected rows and uses all columns. Let $G_A$ be the gcd of the
$A_J$. For $G_B$ take the gcd of \emph{all} maximal minors of the
$(z+r)\times z$ matrix with row labels $[x,D+r)$ and the original
columns, including minors that omit some of the appended rows.
Normalize both gcds as monic products of cyclotomics without powers of
$q$. By Lemma~\ref{lem:complement},
\begin{align}
 A_J&=P_z\big([r,x)\cup J\cup[D,D+y)\big),\label{eq:setsA}\\
 B_J&=P_z\big([0,x)\cup J\cup[D+r,D+y)\big).\label{eq:setsB}
\end{align}
In \eqref{eq:setsA} the row labels were first reduced by $r$ to
start the column indices at zero, and the complementary set and the
denominator in \eqref{eq:P} were then translated by $r$.
In \eqref{eq:setsB} allowing $J$ to run over the $r$-subsets of
$[x,D+r)$ gives all the minors used for $G_B$.
Lemma~\ref{lem:gcd}, on the intervals $[r,D+y)$ and $[0,D+y)$,
shows that each gcd generates its corresponding ideal.

Take the two vectors
\begin{equation}\label{eq:vectors}
 \matA=(A_J/G_A)_J,\qquad \matB=(B_J/G_B)_J ,
\end{equation}
both indexed only by $J\subset[x,D)$, $|J|=r$, with coordinates in
$\bigwedge^k R^z$ labelled by $I$. Write $H_-,H_0,H_+$ for the
products over $d\in\D$ satisfying $a+c<d$, $a+c=d$, $a+c>d$,
respectively. Put $H_{\le}=H_-H_0$ and $H_{\ge}=H_+H_0$.
Statements over a quotient by an empty product are omitted.

\begin{lemma}\label{lem:bases}
The vector $\matA$ generates $\LL$ over $R/(H_{\le})$ and $\matB$
generates $\LL$ over $R/(H_{\ge})$, where the line is extended by
base change in each case.
\end{lemma}

\begin{proof}
We first prove, writing $\nu_d=\ord_{\Phi_d}$, that
\begin{equation}\label{eq:nonzero}
 a+c\le d\ \Longrightarrow\ \nu_d(G_A)=0,\qquad
 a+c\ge d\ \Longrightarrow\ \nu_d(G_B)=0.
\end{equation}
By \eqref{eq:factor} we need only place the $r$ points of $J$ so
the final counts are balanced. Set $\tau=s-d$ and subtract
$\lfloor x/d\rfloor+\lfloor y/d\rfloor$ from the counts of the two
fixed intervals in each formula.

If $a+c\le d$ let $w=a+c$. In \eqref{eq:setsA} the reduced counts
are the sum of the indicators of
\[
 [r,a),\qquad [w,d),\qquad [0,\tau).
\]
There are $\min(c,d-b)$ empty classes, forming $[\max(a,\tau),w)$,
and $\min(a,\tau)-r$ double classes. Here
$r=\min(a,c,d-b,\tau)$ by \eqref{eq:delta}.
Thus there are at least $r$ empty classes, and either there are exactly
$r$ or there are no double classes. The empty classes lie in $[a,w)$
and are available in $[x,D)$. Choose any $r$ of them, once each.

If $a+c\ge d$ let $w=a+c-d$. In \eqref{eq:setsB} the two indicators
are those of
\[
 [0,a),\qquad [w+r,\tau).
\]
There are $\min(d-a,2d-s)$ empty classes, forming $[\max(a,\tau),d)$,
and $\min(d-c,b)-r$ double classes. Now
$r=\min(d-a,d-c,b,2d-s)$. Again the empty classes are available in
$[x,D)$ and adding one point in each of $r$ such classes gives balance.
This proves \eqref{eq:nonzero}.

For a primitive $d$th root $\zeta_d$ with $d\in\D$, the matrix
$T(\zeta_d)$ has rank $k$ and $g_k(\zeta_d)\ne0$ by
Proposition~\ref{prop:ideal}. Hence its $k$th exterior power has
the same image line as the normalized matrix in \eqref{eq:normalized}.
Over the field $\Q(\zeta_d)$ on the first side, $\matA$ is a multiple
of a column of this exterior power. On the second side, expansion of
$B_J$ along the appended rows expresses the vector $(B_J)_J$ as a
combination of the columns with coefficients independent of $I$.
Division by $G_B$ is legitimate in this field by \eqref{eq:nonzero}.

These field statements imply membership in the corresponding lines
over the two quotient rings. Indeed each quotient ring injects into
the product of its rational field components, and the quotient of the
ambient exterior power by the line is projective. It is therefore
torsion free as an abelian group, so membership can be checked after
tensoring with $\Q$.

The coordinates of $\matA$ generate the unit ideal over $R$ by the
gcd calculation. For $\matB$ consider a maximal minor used for $G_B$
that omits an appended row. It has more than $k$ rows of $T$, so it
vanishes in every field component on the second side. It still vanishes
there after division by $G_B$, and hence modulo $H_{\ge}$.
The full family of normalized maximal minors generates the unit ideal.
The remaining coordinates, exactly those of $\matB$, consequently do
so modulo $H_{\ge}$. In a line that is a direct summand, a vector whose
coordinates generate the unit ideal is a basis, as can be seen locally.
\end{proof}

\subsection{Comparing the two bases}
Let $\D_0=\{d\in\D:d\mid D\}$, so $H_0=\prod_{d\in\D_0}\Phi_d$.
Use the fixed choice $J_*=[x,x+r)$ and the rational function
\begin{equation}\label{eq:ratio}
 W=\frac{B_{J_*}}{A_{J_*}}\frac{G_A}{G_B}.
\end{equation}
All its factors are powers of $q$ and cyclotomics by \eqref{eq:factor}.
The two unnormalized minors in \eqref{eq:ratio} can vanish simultaneously
on the overlap.

\begin{lemma}\label{lem:ratio}
For $d\in\D_0$, $W$ is regular and nonzero at $\zeta_d$, and
$\matB(\zeta_d)=W(\zeta_d)\matA(\zeta_d)$.
\end{lemma}

\begin{proof}
Here $a+c=d$ and $\tau=b$. Both choices in the proof of
Lemma~\ref{lem:bases} permit the same $J$ with $r$ distinct residues
in $[\max(a,b),d)$. Thus $A_J$ and $B_J$ are both nonzero at $\zeta_d$.
These residues and those of $J_*$, which are $[a,a+r)$, all avoid $[0,r)$.

The fixed sets in \eqref{eq:setsA} and \eqref{eq:setsB} differ by
replacing $D+l$ by $l$ for $0\le l<r$. In the Vandermonde expression
\eqref{eq:P} the only part of $B_J/A_J$ depending on $J$ is
\[
 \prod_{u\in J}\prod_{l=0}^{r-1}
      \frac{q^{-u}-q^{-l}}{q^{-(D+l)}-q^{-u}}.
\]
Each fraction becomes $-1$ at $\zeta_d$ for both $J$ and $J_*$.
Thus the quotient of the two rational ratios is regular there with
value $1$. Comparison at the nonvanishing coordinate $J$ proves the
claim since both vectors span the same line and \eqref{eq:nonzero}
holds on both sides.
\end{proof}

\section{Extending the ratio to a unit}\label{sec:unit}

The values of $W$ on the common components are prescribed. To combine
the two bases it suffices to realize these values by one unit of $C$.
We first restrict the possible cyclotomic factors of $W$.

\begin{lemma}\label{lem:cancel}
For every $n\ge1$ one has
\begin{equation}\label{eq:cancel}
 \nu_n(W)=0\quad\text{if }n\mid D
 \quad\text{or if }d\mid n\text{ for some }d\in\D_0 .
\end{equation}
\end{lemma}

\begin{proof}
At modulus $n$, let $m_A,m_B$ be the least increases of $E_n$ on
adjoining $r$ points to the two fixed sets in \eqref{eq:setsA}
and \eqref{eq:setsB}. The available intervals are respectively $[x,D)$
and $[x,D+r)$. Let $t_A,t_B$ be the increases for the choice $J_*$.
In each normalized minor the fixed collisions and the baseline cancel.
Thus \eqref{eq:factor} gives
\begin{equation}\label{eq:diff}
 \nu_n(W)=(t_B-t_A)-(m_B-m_A).
\end{equation}

\smallskip
\noindent\emph{Divisors of $D$.}
If $n\mid D$, the replacement $D+l\mapsto l$ preserves every residue.
The fixed counts coincide and $t_A=t_B$. Although the second interval
offers more points, the capacities for the first problem are balanced,
since its full interval is $[r,D+y)$. Given any selection for the second
problem exceeding some first capacity $u$, another class must lie below
its first capacity $v$, since $r\le z$. Transfer one added point
between these classes. The removal saves at least $u$ collisions and
the addition costs at most $v-1\le u$. Repetition makes the counts
feasible for the first problem. Conversely the first available interval
is contained in the second. Hence $m_A=m_B$, even when $n<r$.

\smallskip
\noindent\emph{Multiples of an overlap index.}
Suppose $d\in\D_0$ divides $n$ but $n\nmid D$.
For the rest of this proof take $a,b,c$ to be the residues of $x,y,z$ modulo
\emph{$n$}, and let $w=D\bmod n$. Since $w$ is a nonzero multiple
of $d$ and $D+y\equiv y\bmod d$, the bounds at modulus $d$ give
\begin{equation}\label{eq:liftbounds}
 r\le a,b,c,w,(w+b)\bmod n\le n-r.
\end{equation}
Indeed a residue between $r$ and $d-r$ stays between $r$ and $n-r$
when lifted modulo $n$, and $d\ge2r$. In particular $w+b\ne n$ and
$w\ne a$.

After subtracting $\lfloor x/n\rfloor+\lfloor y/n\rfloor$ from the
fixed counts, write
\begin{align*}
 f&=\ind_{[0,a)}+\ind_{[w,w+b)\bmod n},\\
 f_A&=f-\ind_{[0,r)},\qquad f_B=f-\ind_{[w,w+r)}.
\end{align*}
The subtraction affects all four costs in \eqref{eq:diff} equally.
Both reduced counts are nonnegative. The residues $[a,a+r)$ of $J_*$
avoid both subtracted intervals, since $w-a\equiv c\bmod n$ and
\eqref{eq:liftbounds} holds. Thus $t_A=t_B$.

In each of the following cases we can use $r$ distinct residues from
the smaller available interval $[x,D)$ to attain both minima.
\begin{itemize}
\item If $w>a$, the classes in $[\max(a,w+b-n),w)$ have both counts
zero. There are $\min(c,n-b)\ge r$ such classes.
\item If $w<a$ and $w+b<n$, both counts vanish on
$[\max(a,w+b),n)$, of length at least $r$ by \eqref{eq:liftbounds}.
\item If $w<a$ and $w+b>n$, the two intervals defining $f$ cover all
classes. Both subtracted intervals are in their intersection since
$w+b-n\ge r$ and $a-w=n-c\ge r$. Both counts are therefore at least
one, and both are exactly one on $[a,n)$, of length at least $r$.
\end{itemize}
The asserted availability follows by starting at residue $a$ and
proceeding for $z$ steps to $w$. This proves $m_A=m_B$ and completes
the proof of \eqref{eq:cancel}.
\end{proof}

\begin{lemma}\label{lem:extend}
There is a unit $\widetilde W\in C^\times$ whose value at every
$\zeta_d$, $d\in\D_0$, is $W(\zeta_d)$.
\end{lemma}

\begin{proof}
If $\D_0$ is empty take $\widetilde W=1$. Otherwise it suffices, by
Lemma~\ref{lem:cancel} and the factorization of $W$, to represent each
$\Phi_n$ satisfying
\begin{equation}\label{eq:ncond}
 n\nmid D,\qquad d\nmid n\quad(d\in\D_0)
\end{equation}
by a unit with the prescribed values. Choose a prime $p$ with
$v_p(n)>v_p(D)$. For $[u]_X=1+X+\cdots+X^{u-1}$, M\"obius inversion
gives
\begin{equation}\label{eq:mob}
 \Phi_n(q)=\prod_{\substack{h\mid n\\p\nmid h}}
               [p]_{q^{n/(ph)}}^{\mu(h)}.
\end{equation}
Indeed pair the divisors $h,ph$ in the usual product of powers of
$1-q^{n/h}$.

Fix such an $h$, let $b=n/(ph)$, $g=\gcd(b,D)$ and
$L=\lcm_{d\in\D}d$. Since $v_p(b)\ge v_p(D)$ we have
$\gcd(p,D/g)=1$. Choose positive integers $u,v$ with
\[
 u\equiv p\pmod{D/g},\qquad v\equiv b/g\pmod{D/g},\qquad
 \gcd(uv,L)=1.
\]
The prescribed classes are units modulo $D/g$. For every prime of $L$
outside this modulus prescribe $u,v\equiv1$ at that prime and apply
the Chinese remainder theorem. Set $b'=gv$. We have $b'\equiv b\bmod D$,
and no $d\in\D$ divides $b'$. Otherwise $d\mid g$, forcing both
$d\in\D_0$ and $d\mid n$, contrary to \eqref{eq:ncond}.

Put $\eta=q^{b'}$ in $C$. Then $\eta^L=1$ and $1-\eta$ is a
nonzerodivisor, as it is nonzero in every field component.
Choose a positive $w$ with $uw\equiv1\bmod L$. We have the explicit
inverse identity
\[
 [u]_\eta[w]_{\eta^u}=[uw]_\eta=1,
\]
where the last equality follows on multiplying by $1-\eta$ and
cancelling. Thus $[u]_{q^{b'}}$ is a unit on the whole quotient.
At $d\in\D_0$ we have $\zeta_d^{b'}=\zeta_d^b$, of order dividing
$D/g$ and greater than $1$. Consequently
\[
 [u]_{\zeta_d^{b'}}=\frac{1-(\zeta_d^b)^u}{1-\zeta_d^b}
                   =[p]_{\zeta_d^b}.
\]
Use these units in \eqref{eq:mob} and then in the factorization of $W$,
retaining its Laurent unit. Negative powers are allowed since all the
replacements are units of $C$.
\end{proof}

\begin{example}\label{ex:ratio}
Take $(x,y,z)=(5,3,3)$ and $r=1$. The sets of indices for
$H_-,H_0,H_+$ are $\{10\},\{2,4\},\{6\}$, respectively.
The three choices in \eqref{eq:setsA} and the four choices in the
extended family \eqref{eq:setsB} give, by \eqref{eq:factor},
\[
 G_A=\Phi_6\Phi_7^2\Phi_8^2\Phi_9,\qquad
 G_B=\Phi_7\Phi_8^2\Phi_9^2\Phi_{10}.
\]
At $J_*=\{5\}$ the normalized coordinates are $q^{20}\Phi_4$ and
$q^{45}\Phi_4\Phi_5$. Both vanish at $q=i$. Their ratio after cancellation
is $W=q^{25}\Phi_5$, which fails to be a unit of $C$ since
$\Phi_5\equiv\Phi_{10}\bmod 2$. Yet $\Phi_5-1=q\Phi_2\Phi_4$ and
$q^4\equiv1\bmod\Phi_2\Phi_4$, so $\widetilde W=q$ works.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to combine the bases of Lemma~\ref{lem:bases}.
First $(H_-,H_+)=R$. In fact, for $a+c<d$ only the entries
\[
 a,\quad c,\quad d-b,\quad s-d
\]
can attain $r$ in \eqref{eq:delta}, because $d-c,d-a,2d-s,b$,
respectively, are strictly larger. For $a+c>d$ the reverse inequalities
hold. If $d\mid d'$ and both indices belong to $\D$, each of the eight
entries attaining $r$ at $d'$ must also attain $r$ at $d$. Corresponding
entries are congruent modulo $d$, and all eight at $d$ lie in $[r,d-r]$.
Thus indices on opposite strict sides are incomparable by divisibility.
The residue field argument of Lemma~\ref{lem:gcd} proves comaximality.

By Lemmas~\ref{lem:ratio} and \ref{lem:extend},
$\widetilde W\matA=\matB$ modulo $H_0$, since equality holds on all its
rational field components. The ideal identities
\[
 (H_{\le})+(H_{\ge})=(H_0),\qquad
 (H_{\le})\cap(H_{\ge})=(H)
\]
follow from comaximality of the strict sides and unique factorization,
respectively. Hence each pair of coordinates lifts to a common coordinate
modulo $H$. The resulting vector belongs to $\LL$ by the same
torsion freeness argument as in Lemma~\ref{lem:bases}. Its coordinates
generate the unit ideal because every maximal ideal containing $H$
contains $H_{\le}$ or $H_{\ge}$, and it is a basis on each side.
This proves that $\LL_r$ is free for every required $r$.
Propositions~\ref{prop:criterion} and \ref{prop:ideal} give the Smith
form of $T$. Proposition~\ref{prop:graph} gives that of the original
hexagon, completing the proof.
\end{proof}

\section{The polynomial matrix before inverting the weight}\label{sec:polynomial}

An arbitrary change of edge weights by Laurent units need not be
invertible over $\Z[q]$. For the specific coefficients in \eqref{eq:T}
one can keep track of the powers of $q$ as well.

\begin{samepage}
\begin{corollary}\label{cor:polynomial}
Put $\beta_i=i\binom{\pos{x-z+i}}{2}$ for $0\le i\le z$ and
$\alpha_i=\beta_i-\beta_{i-1}$ for $1\le i\le z$.
Over $\Z[q]$ the matrix $T$ has Smith form
\[
 \diag(q^{\alpha_1}s_1,\ldots,q^{\alpha_z}s_z).
\]
Adjoining $I_{m-z}$ gives a Smith form for \eqref{eq:graph} over the
same ring. These equivalences specialize to any value of $q$ in any
commutative ring with identity.
\end{corollary}
\end{samepage}

\begin{proof}
For $k\ge1$ and $t=z-k$, put $l=\pos{x-t}$. In \eqref{eq:factor}
the first $l$ points are fixed, so $\omega_k(S)\ge k\binom l2=\beta_k$.
The allowed set $[0,l)\cup[k+l,k+N)$ attains equality.
It follows that $I_k(T)=(q^{\beta_k}g_k)$ over $\Z[q]$.
Indeed, after division by this generator, the minors generate the unit
ideal away from $q$ by Proposition~\ref{prop:ideal}. At every maximal
ideal containing $q$, the normalized determinant for the displayed set
has constant term $1$ since $\Phi_d(0)=1$ for $d\ge2$.
Here Lemma~\ref{lem:straight} permits the same division of the two
families of generators. The exponents $\alpha_i$ are nonnegative and
nondecreasing. For $u=x-z+i$ they are zero if $u\le0$ and otherwise
equal $\binom u2+(i-1)(u-1)$.

Over $\Z[[q]]$ the determinantal ideals are $(q^{\beta_k})$.
After dividing the entries by $q^{\alpha_1}$, their constant terms
have gcd $1$. Integer Smith operations on the constant matrix put a
$1$ in its upper left corner. The resulting power series entry is a unit.
Pivoting leaves the ideals $(q^{\beta_k-k\alpha_1})$ in order $k-1$
on the remaining block. Induction gives the diagonal powers $q^{\alpha_i}$
over $\Z[[q]]$. Scale one column of the right basis and compensate on
the left to make its determinant $1$.

If $\alpha_z>0$, reduce this right basis modulo $q^{\alpha_z}$.
Over $\Z[q]/(q^{\alpha_z})$ a determinant-one matrix is a product of
elementary matrices. Reduce first modulo $q$ and lift ordinary integer
elementary operations. A matrix congruent to the identity modulo the
nilpotent ideal $(q)$ can be eliminated using its unit pivots.
The remaining diagonal is a product of pairs $\diag(u,u^{-1})$ as before.
For size one the determinant-one matrix is the identity.

Let $H$ now be the product in \eqref{eq:combined} for $T$, taking $H=1$
if $J$ is empty. Since $H(0)=1$, $R/(H)=\Z[q]/(H)$. The elementary right
basis there from Proposition~\ref{prop:criterion} and the one modulo
$q^{\alpha_z}$ combine by the Chinese remainder theorem. More explicitly,
lift the elementary factors of either basis with coefficients zero in
the other quotient, omitting any trivial quotient. This gives a matrix
$U\in\GL_z(\Z[q])$. Column $i$ of $TU$ is divisible by $q^{\alpha_i}$
and by each of the required cyclotomics, including $H_z=s_1$ by the
ideal of entries. After dividing the columns by $q^{\alpha_i}s_i$,
the determinant is a unit by the formula for $I_z(T)$.
The assertion about \eqref{eq:graph} follows from
Proposition~\ref{prop:graph}. Both changes of basis and their inverses
can be evaluated in the target ring.
\end{proof}

\end{document}